\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.11in,vmargin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Boundedness of Smooth Fano Varieties in Every Characteristic},pdfauthor={Sayed Barez},
 pdfsubject={Uniform adjoint positivity and boundedness over the integers},
 pdfkeywords={Fano varieties, positive characteristic, Seshadri constants, Frobenius trace,
rational curves}}
\newtheorem{theorem}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{definition}
\newtheorem{rem}[prop]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\cX}{\mathcal X}
\newcommand{\cP}{\mathcal P}
\newcommand{\cI}{\mathcal I}
\newcommand{\m}{\mathfrak m}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\mult}{mult}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\td}{td}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\length}{length}
\DeclareMathOperator{\Hilb}{Hilb}

\DeclareMathOperator{\im}{im}
\allowdisplaybreaks[1]
\title{\LARGE Boundedness of Smooth Fano Varieties\\[3pt]in Every Characteristic}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For every positive integer $n$ we construct a smooth projective family over a scheme of finite type over $\mathbb Z$ whose geometric fibers include every smooth Fano $n$-fold in every characteristic. We give explicit bounds, depending only on $n$, for a very ample anticanonical multiple, the anticanonical volume and the dimensions of the anticanonical linear systems. The main positivity result is a uniform lower bound for the Seshadri constants of ample Cartier divisors $L$ with $L-K_X$ nef. In positive characteristic we use Frobenius trace to control multiplication of sections and restriction to finite linear sections. A curve with a small Seshadri ratio then forces a contradiction between the length of a linear section and divisibility of its degree. Finally, ambient principal parts propagate orders of vanishing along chains of rational curves without a freeness or separability hypothesis.
\end{abstract}

\section{Introduction}

A smooth Fano variety is a smooth projective geometrically integral variety whose
anticanonical divisor is ample. We prove boundedness with the dimension as the only parameter.

\begin{theorem}[Boundedness over the integers]\label{thm:family}
For each $n\ge1$ there exist a scheme $S_n$ of finite type over $\Spec\Z$ and a smooth
projective morphism
\[
                         \pi_n:\cX_n\longrightarrow S_n
\]
whose geometric fibers are smooth Fano $n$-folds. For every field $k$ and every smooth Fano
$n$-fold $X/k$, there is a point $s\in S_n(k)$ with $(\cX_n)_s\simeq X$ over $k$.
\end{theorem}

The same family works in characteristic zero and at every prime, including $2$ and $3$. The
Picard number is unrestricted. We require no Frobenius splitting of $X$. The base $S_n$ can
be disconnected. Theorem~\ref{thm:family} concerns smooth varieties. The boundedness problem
for singular $\eps$-log canonical Fano varieties in positive characteristic is separate from
the result here. For the characteristic-zero theorem in that setting see \cite[Theorem~1.1]{Bir}.

The characteristic-zero boundedness theorem of Koll\'ar, Miyaoka and Mori \cite{KMM} uses
rational curves of bounded degree. In arbitrary characteristic one still has a chain of
rational curves of bounded total anticanonical degree joining two points
\cite[V.2.14(1)]{Kol}. The challenge for the multiplicity argument is that a section may
vanish identically along several consecutive curves in the chain. We first construct a
uniform embedding and then use its cotangent bundle to control vanishing along each
individual curve.

\subsection{Effective bounds}

Write $K=K_X$ and use additive notation for Cartier divisors. For an ample Cartier divisor
$L$ on a smooth projective variety over an algebraically closed field put
\[
       \eps(L;x)=\inf_{C\ni x}\frac{L\cdot C}{\mult_x C},
       \qquad \eps(L)=\inf_{x\in X(k)}\eps(L;x),
\]
where $C$ runs through integral curves. For a positive integer $n$ set
\begin{equation}\label{eq:constants}
 \begin{aligned}
   a&=n+1, & t&=2a^2+1,\\
   r&=\binom{n+t-1}{n}-1, & B_n&=\binom{r+n+1}{n+1}.
 \end{aligned}
\end{equation}
We use the following positivity statement for arbitrary smooth projective varieties.

\begin{theorem}[Adjoint positivity]\label{thm:epsilon}
Let $X$ be smooth, integral and projective of dimension $n\ge1$ over an algebraically closed
field of any characteristic. If $L$ is an ample Cartier divisor and $L-K$ is nef, then
\begin{equation}\label{eq:lower}
                         \eps(L;x)\ge B_n^{-1}
                    \qquad\text{for every closed point }x\in X.
\end{equation}
For every $\ell\ge0$ and integer $m>n(\ell+1)B_n$, the systems of $K+mL$ and $(m+1)L$ are
$\ell$-jet ample. In positive characteristic their Frobenius-stable subspaces already have
this property.
\end{theorem}

In particular, the theorem applies to $-K$ on a smooth Fano variety, to $K$ when $K$ is
ample, and to $K+(n+2)A$ for any ample Cartier divisor $A$. The last application gives the
dimension-only bounds asked for in R\"osler's Conjectures~1.1 and~1.3 \cite{Ros} and
Murayama's Conjecture~1.3.3 \cite{Mur}. The dependence on the jet order is linear. Our
estimate for $B_n$ grows faster than a polynomial in $n$, leaving the polynomial requirement
in \cite[Conjecture~1.2.2]{Mur} open.

\begin{theorem}[Anticanonical bounds]\label{thm:volume}
For a smooth Fano $n$-fold $X$ over any field put $A=-K_X$ and define
\begin{equation}\label{eq:volumeconstants}
 \begin{aligned}
 M&=2nB_n+2, & Q&=2(n-1)M,\\
 D&=(n+1)2^n, & R&=D(1+Q)^D .
 \end{aligned}
\end{equation}
Then $MA$ is very ample and
\begin{equation}\label{eq:volume}
        h^0(X,bA)\le\binom{n+bR}{n}\quad(b\ge1),
                      \qquad A^n\le R^n .
\end{equation}
\end{theorem}

\subsection{The argument}

Sections~\ref{sec:trace} and~\ref{sec:koszul} give the two properties of the linear systems
used in Section~\ref{sec:span}. The scale in the proof of Theorem~\ref{thm:epsilon} is chosen
from the unknown number $\delta=\eps(L)$. A multiple of size comparable to $1/\delta$
separates first jets. A curve approaching the infimum then has bounded degree divided by its
multiplicity in a related embedding. Its linear span has dimension at most $r$ by a local jet
count. A positive-dimensional component of the intersection with that span has degree
divisible by the embedding multiple.

The upper bound for this degree comes from a second use of jets, now on a finite linear
section. A Koszul argument shows that forms of degree $n+1$ on the span prescribe every value
on this finite scheme, including its nilpotent structure. Thus the length is at most $B_n$.
The two bounds force the embedding multiple to be bounded. We also give a shorter route to a
weaker estimate by set-theoretic equations and B\'ezout.

In Section~\ref{sec:chains} we prove Theorem~\ref{thm:volume} using the first nonzero ambient
principal part on each rational curve. The resulting estimate works on nonfree curves,
including inseparable parametrizations. Theorem~\ref{thm:family} follows by bounding the
Chern numbers and applying the relative Hilbert scheme over $\Z$. In Section~\ref{sec:extra} we use the resulting family to obtain the lifting, separable rational connectedness and global $F$-regularity assertions of Corollary~\ref{cor:large} in sufficiently large characteristic.

\section{Trace-stable sections and jets}\label{sec:trace}

In Sections~\ref{sec:trace}--\ref{sec:chern} the field $k$ is algebraically closed unless
otherwise stated. Write $H^0(X,D)$ for the sections of $\OO_X(D)$. Products of linear systems
always denote the linear spans of the products of their sections.

\subsection{The section spaces}

In characteristic $p>0$ let $F$ be absolute Frobenius. Given a Cartier divisor $D$, put
$N=D-K$ and $q=p^e$. The trace on canonical sheaves and the projection formula give
\[
        F^e_*\OO_X(K+qN)\longrightarrow\OO_X(D).
\]
For the induced map on global sections write
\[
       T^e_D:H^0(X,K+q(D-K))\longrightarrow H^0(X,D),
           \qquad S(D)=\bigcap_{e\ge1}\im T^e_D .
\]
We suppress the Frobenius twist of the scalars in the source. The images are $k$-subspaces
since $k$ is perfect. Transitivity of trace makes them decreasing, so the intersection is the
image for every sufficiently large $e$. This is Schwede's stable linear system $S^0$ in the
smooth case with zero boundary \cite{Sch}. We will use stabilization for only finitely many
divisors at a time. No bound on its exponent is required.

In local frames the trace is surjective on stalks. In completed regular parameters, its
action on the coefficient of a local volume form is determined by
\begin{equation}\label{eq:trace}
    c x^\alpha\longmapsto
     \begin{cases}
       c^{1/q}x^\beta,&\alpha=q\beta+(q-1)\mathbf 1,\\
       0,&\text{otherwise},
     \end{cases}
\end{equation}
where $\mathbf 1=(1,\ldots,1)$ and $\beta$ has nonnegative entries. In particular, for $s\in
H^0(X,P)$ the projection formula gives
\begin{equation}\label{eq:product}
        T^e_{D+P}(s^q u)=s\,T^e_D(u),\qquad
        H^0(X,P)\cdot S(D)\subseteq S(D+P).
\end{equation}
For this trace formalism see \cite[\S2.3]{CTX} and \cite[\S4]{Mur}. In characteristic zero we
set $S(D)=H^0(X,D)$ and use the convention $q=1$, $T_D^0=\mathrm{id}$ in arguments with a
trace source.

\begin{lem}\label{lem:residue}
Let $T$ be a finite closed subscheme of $X$ with ideal $\cI$. In characteristic $p>0$ write
$\cI^{[q]}$ for the ideal locally generated by the $q$th powers of elements of $\cI$. If
\[
              H^1\big(X,\cI^{[q]}\otimes\OO_X(K+qN)\big)=0
\]
for all sufficiently large $q=p^e$, then $S(K+N)$ maps onto $H^0(T,\OO_T(K+N))$. The same
conclusion in characteristic zero holds for $q=1$ and $\cI^{[1]}=\cI$.
\end{lem}
\begin{proof}
The vanishing makes the global sections in the source surject onto their restrictions modulo
$\cI^{[q]}$. By \eqref{eq:product} in local frames, trace sends the submodule with
coefficients in $\cI^{[q]}$ into the submodule with coefficients in $\cI$. The quotient
sheaves therefore carry a surjective map by stalk surjectivity. Both have finite support, so
this map is surjective on global sections. In positive characteristic take $e$ beyond
stabilization. For $q=1$ the restriction sequence itself proves the assertion.
\end{proof}

\subsection{Simultaneous jets}

A subspace $V\subseteq H^0(X,D)$ is $\ell$-jet ample if, for every list of distinct closed
points $x_1,\ldots,x_s$ and positive integers $l_i$ with $\sum_i l_i=\ell+1$, the restriction
\[
            V\longrightarrow
            \bigoplus_{i=1}^s
              \OO_X(D)_{x_i}/\m_{x_i}^{l_i}\OO_X(D)_{x_i}
\]
is surjective. The cases $\ell=0$ and $\ell=1$ give global generation and very ampleness. The
following form of the Seshadri jet criterion suffices for our constants. Compare
\cite[Theorem~3.1]{MS} and \cite[Theorem~A]{Mur}.

\begin{lem}\label{lem:jets}
Let $N$ be ample. If $\eps(N;x)>n(\ell+1)$ at every closed point of $X$, then $S(K+N)$ is
$\ell$-jet ample.
\end{lem}
\begin{proof}
Fix the points and multiplicities above. Let $\pi:Y\to X$ be the blowup at the $x_i$, with
exceptional divisors $E_i$. For $n=1$ we take the identity morphism and let $E_i=x_i$. Put
$c=n(\ell+1)$. The one-point Seshadri criterion gives ampleness of the pullback of $N$ minus
$c$ times the exceptional divisor on each separate blowup. The natural map from $Y$ to the
product of the separate blowups is finite, since it is proper and its geometric fibers have
at most one point. Consequently the weighted sum of the pullbacks of these ample classes with
any strictly positive weights is ample. The weights $l_i/(\ell+1)$ give
\begin{equation}\label{eq:ample}
                     \pi^*N-\sum_i n l_i E_i\quad\text{ample}.
\end{equation}

In positive characteristic, Serre vanishing applied to $q$ times \eqref{eq:ample}, with the
fixed twist $\pi^*K$, gives
\[
       H^1\left(X,\OO_X(K+qN)\otimes
                          \prod_i\m_{x_i}^{n l_i q}\right)=0
\]
for $q$ sufficiently large. Indeed pushing down the negative exceptional twists gives the
indicated product of ideals and the first cohomology of the pushforward injects into first
cohomology upstairs. In parameters at $x_i$,
\[
                        \m_{x_i}^{n l_i q}
                             \subseteq(\m_{x_i}^{l_i})^{[q]}.
\]
A monomial of total degree at least $n l_i q$ has some exponent at least $l_i q$. Thus the
restrictions from the trace source onto the prescribed Frobenius thickenings are surjective.
Apply the quotient trace as in Lemma~\ref{lem:residue}.

In characteristic zero use
\[
      \pi^*(K+N)-\sum_i l_i E_i
          =K_Y+\pi^*N-\sum_i(n-1+l_i)E_i .
\]
The divisor added to $K_Y$ is ample by the same product argument, now with weights
$(n-1+l_i)/c$ and any unused weight on the nef class $\pi^*N$. The weights sum to at most one
since $s\le\ell+1$. Kodaira vanishing and the pushforward injection prove the required
surjectivity.
\end{proof}

\section{Division and finite linear sections}\label{sec:koszul}

We use two consequences of Koszul complexes. The first controls multiplication in the stable
subspaces. The second supplies enough sections on a finite base scheme to bound its length.

\begin{lem}[Division]\label{lem:division}
Let $P$ be ample and let $U\subset H^0(X,P)$ be basepoint-free. If $D-K-(n+1)P$ is ample, then
\begin{equation}\label{eq:division}
                         S(D)=U\cdot S(D-P).
\end{equation}
\end{lem}
\begin{proof}
The inclusion from right to left is \eqref{eq:product}. Choose $n+1$ sections
$u_0,\ldots,u_n$ of $U$ with no common zero by successively reducing the dimension of the
common zero set. The ground field is infinite. Take the Koszul complex of
$u_0^q,\ldots,u_n^q$ with the twist $K+q(D-K)$. It is exact and its terms are direct sums of
\[
                 \OO_X\big(K+q(D-K-iP)\big),
                       \qquad 0\le i\le n+1 .
\]
Each $D-K-iP$ is ample. In characteristic $p>0$ all the terms are acyclic in positive degree
for sufficiently large $q=p^e$, by Serre vanishing. In characteristic zero the same holds for
$q=1$ by Kodaira vanishing. The complex of global sections is therefore exact. In particular
each section in the trace source for $D$ has an expression
\[
           \sum_{i=0}^n u_i^q v_i,\qquad
           v_i\in H^0\big(X,K+q(D-P-K)\big).
\]
Taking trace beyond stabilization for $D$ and $D-P$ and using \eqref{eq:product} proves
\eqref{eq:division}.
\end{proof}

\begin{lem}[Finite base scheme]\label{lem:finite}
Let $P$ be ample and let $U\subset H^0(X,P)$ have finite base scheme $T$. Give $T$ the ideal
defined by the image of $U\otimes\OO_X(-P)\to\OO_X$. If $D-K-nP$ is ample, then
\begin{equation}\label{eq:restrict}
                    S(D)\longrightarrow H^0(T,\OO_T(D))
                   \quad\text{is surjective}.
\end{equation}
\end{lem}
\begin{proof}
Take the Koszul complex on the $q$th powers of a basis of $U$ and twist by $K+q(D-K)$. Write
$C_i,Z_i,\mathcal B_i$ for its terms, cycles and boundaries in homological degree $i$. Its
positive homology is supported on $T$ because the complex is exact away from the base scheme.
The same vanishing argument as above gives $H^i(X,C_i)=0$ for $1\le i\le n$, with zero terms
allowed. From
\[
 \begin{aligned}
       0&\longrightarrow Z_i\longrightarrow C_i\longrightarrow \mathcal B_{i-1}\longrightarrow0,\\
       0&\longrightarrow \mathcal B_i\longrightarrow Z_i\longrightarrow Z_i/\mathcal
B_i\longrightarrow0
 \end{aligned}
\]
we obtain
\[
         H^i(X,\mathcal B_{i-1})\hookrightarrow H^{i+1}(X,Z_i)
                         \simeq H^{i+1}(X,\mathcal B_i),\qquad 1\le i\le n.
\]
The isomorphism uses vanishing of the positive cohomology of $Z_i/\mathcal B_i$. Iterating,
we get $H^1(X,\mathcal B_0)=0$ since $H^{n+1}(X,\mathcal B_n)=0$. Here $\mathcal
B_0=\cI_T^{[q]}\otimes\OO_X(K+q(D-K))$. Lemma~\ref{lem:residue} gives \eqref{eq:restrict}.
This argument retains the scheme structure of $T$.
\end{proof}

\subsection{The multiplication identity}

Let $H$ and $H-K$ be ample and suppose $W=S(H)$ defines a closed embedding. Put
\[
                         P=aH,\qquad V=S(P),\qquad a=n+1 .
\]
The inclusion $W^a\subset V$ shows that $V$ also defines a closed embedding, since it
contains the system obtained from the $a$th Veronese map. For every $b\ge a+1$ apply
Lemma~\ref{lem:division} to $W$ and $bH$. The positivity required is that of $(b-n-1)H-K$,
which follows from ampleness of $H-K$. Iterating gives
\begin{equation}\label{eq:multiply}
                S(jP)=W^{(j-1)a}S(aH)=V^j
                               \qquad (j\ge1).
\end{equation}
For the second equality group the $W$ factors in blocks of size $a$ and use
\eqref{eq:product} for the reverse inclusion. In particular \eqref{eq:multiply} identifies
$S(jP)$ with the image of the degree-$j$ forms on $\PP(V^\vee)$ under restriction.

\begin{prop}\label{prop:linear}
In the embedding by $V$ the following assertions hold.
\begin{enumerate}
\item The image of $X$ is cut out set-theoretically by forms of degree $n+2$.
\item If $\Lambda\subseteq\PP(V^\vee)$ is a linear space and $T$ is a finite scheme obtained
by intersecting $X\cap\Lambda$ with further hyperplanes, then
\begin{equation}\label{eq:length}
                      \length T\le\binom{\dim\Lambda+n+1}{n+1}.
\end{equation}
\end{enumerate}
\end{prop}
\begin{proof}
Let $[\lambda]\in\PP(V^\vee)$ lie outside $X$. The hyperplane $U=\ker\lambda$ is
basepoint-free on $X$, since a base point would represent $[\lambda]$ by evaluation. Apply
Lemma~\ref{lem:division} with the present $P$ and $D=(n+2)P$. The required difference $P-K$
is ample. Equation~\eqref{eq:multiply} gives $V^{n+2}=U\cdot V^{n+1}$. If $s\in V$ satisfies
$\lambda(s)=1$, write $s^{n+2}$ in the section ring as a sum of products each with one factor
in $U$. The difference in $\Sym^{n+2}V$ of the corresponding expressions vanishes on $X$ and
evaluates to one at $\lambda$.

For the second assertion take $U$ spanned by the linear equations of $\Lambda$ and the extra
hyperplanes. Its base scheme on $X$ is $T$. Use Lemma~\ref{lem:finite} with $D=(n+1)P$, again
using ampleness of $P-K$. By \eqref{eq:multiply} all values on $T$ come from degree-$(n+1)$
forms on $\PP(V^\vee)$. They factor through the space of such forms on $\Lambda$ since $T$ is
scheme-theoretically contained there. The restriction of a line bundle to a finite scheme has
a space of sections of dimension its length. This proves \eqref{eq:length}.
\end{proof}

\section{A uniform Seshadri bound}\label{sec:span}

\subsection{The span of a curve of high multiplicity}

\begin{lem}\label{lem:span}
Let $V\subset H^0(X,P)$ define a closed embedding. If an integral curve $C\subset X$ through
a closed point $x$ satisfies
\[
                       P\cdot C<t\,\mult_x C
\]
for a positive integer $t$, then its linear span in $\PP(V^\vee)$ has dimension at most
$\binom{n+t-1}{n}-1$.
\end{lem}
\begin{proof}
A section in $V$ of order at least $t$ at $x$ vanishes on $C$. Indeed, otherwise on the
normalization of $C$ its vanishing order on each branch over $x$ would be at least $t$ times
the order of the pulled-back maximal ideal. The sum of the latter orders is $\mult_x C$, as
is seen by taking a general linear combination of local parameters, which realizes the
minimum simultaneously on the finitely many branches. This gives $P\cdot C\ge t\mult_x C$, a
contradiction. Compare \cite[Lemma~2.8]{Ros}.

Thus the kernel of restriction to $\OO_{X,x}/\m_x^t$ in a local frame is contained in the
kernel of restriction to $C$. The latter restriction has rank at most
$\length(\OO_{X,x}/\m_x^t)=\binom{n+t-1}{n}$ by smoothness. The dimension of the span is this
restriction rank minus one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:epsilon}]
Put $\delta=\eps(L)$. It is positive because some multiple of $L$ is very ample, and a very
ample bundle has Seshadri constant at least one at every point. For \eqref{eq:lower} we may
restrict to $\delta\le1$. Choose
\begin{equation}\label{eq:scale}
       m=\left\lfloor\frac{2n}{\delta}\right\rfloor+1,\qquad
       H=(m+1)L,\qquad P=aH.
\end{equation}
Since $H-K=mL+(L-K)$ is the sum of an ample and a nef divisor, it is ample, and
\[
                   \eps(H-K;x)\ge m\delta>2n
\]
at every closed point. By Lemma~\ref{lem:jets} the space $S(H)$ defines a closed embedding.
We can therefore use Proposition~\ref{prop:linear} for the embedding by $S(P)$.

We choose the curve only after choosing this embedding. With the scale in \eqref{eq:scale} and $t$ in
\eqref{eq:constants}, we obtain
\[
       \eps(P)=a(m+1)\delta\le a(2n+2\delta)
                    \le 2a^2<t .
\]
By the definition of the infimum some integral curve $C$ and closed point $x\in C$ satisfy
$P\cdot C<t\mult_x C$. This choice does not require a curve attaining the Seshadri constant.
Lemma~\ref{lem:span} gives
\[
                   \dim\Lambda\le r,\qquad \Lambda=\langle C\rangle .
\]

Let $Z$ be a component of maximal dimension $s$ of $X\cap\Lambda$, with its reduced
structure. We have $s\ge1$ since the intersection contains $C$. Intersect $X\cap\Lambda$ with
$s$ general hyperplanes to obtain a finite scheme $T$. Its length is at least the degree of
$Z$, since the general linear section of $Z$ is a closed subscheme of $T$. On the other hand
the degree in this embedding is
\[
              \deg_P Z=\big(a(m+1)\big)^s (L^s\cdot Z).
\]
The last intersection number is a positive integer by ampleness and the Cartier hypothesis.
Combining this divisibility with \eqref{eq:length} yields
\begin{equation}\label{eq:decisive}
               a(m+1)\le\deg_P Z\le\length T
                        \le\binom{r+n+1}{n+1}=B_n .
\end{equation}
In particular $2n/\delta<m<B_n$. This proves \eqref{eq:lower}.

Now take any integer $m>n(\ell+1)B_n$. Both $mL$ and $(m+1)L-K=mL+(L-K)$ are ample of
Seshadri constant at least $m/B_n>n(\ell+1)$. Apply Lemma~\ref{lem:jets} to each to obtain
the jet assertions.
\end{proof}

\begin{rem}
The first part of Proposition~\ref{prop:linear} gives an alternative to the finite scheme
argument. Within $\Lambda$, cut successively by equations of degree $n+2$ defining $X$
set-theoretically. Start with $\Lambda$ and, whenever the current irreducible variety
containing $Z$ is not contained in $X$, use an equation nonzero on it. Keep a component
containing $Z$. Dimension drops at each step, and the process ends at $Z$ by maximality.
B\'ezout gives $\deg_P Z\le(n+2)^r$. Replacing $B_n$ by this larger bound in
\eqref{eq:decisive} proves the same qualitative result using only division by basepoint-free
systems.
\end{rem}

\subsection{Consequences for adjoint systems}

For an ample Cartier divisor $A$, the smooth cone theorem in arbitrary characteristic
\cite[Theorem~8.1]{Deb} gives nefness of $K+(n+1)A$. Indeed each $K$-negative extremal ray is
generated by a rational curve of anticanonical degree at most $n+1$, and the $A$-degree of
each such curve is at least one. Thus
\[
             L=K+(n+2)A\quad\text{is ample},\qquad L-K=(n+2)A .
\]
In particular $\eps(K+(n+2)A;x)\ge B_n^{-1}$. This also gives the moving Seshadri bound since
the divisor is ample \cite[Proposition~3.2.5(iv)]{Mur}. For
\[
                         b=n(\ell+1)B_n+1
\]
and for every larger integer $b$, Theorem~\ref{thm:epsilon} gives $\ell$-jet ampleness of
\[
                         S\big((b+1)K+b(n+2)A\big).
\]
The estimate applies in particular to global generation and very ampleness. It allows both
coefficients of the adjoint expression to vary with $n$.

For the constants in \eqref{eq:constants} one has $\log B_n=O(n^2\log(n+1))$, by the binomial
estimates for $r+1$ and $B_n$. If either $L=K$ or $L=-K$ is ample, then $L-K$ is nef. In both
cases
\begin{equation}\label{eq:embed}
                        M L\quad\text{is very ample},
                        \qquad M=2nB_n+2 .
\end{equation}
This last statement follows by taking $\ell=1$ and $m=M-1$ in Theorem~\ref{thm:epsilon}.

\section{Anticanonical volume from rational chains}\label{sec:chains}

Let $X$ be a smooth Fano $n$-fold. Put $A=-K_X$ and $H=MA$, using \eqref{eq:embed}. The
cotangent sequence of the embedding by $H$ gives a surjection
\[
                  \Omega_{\PP}^1(2)|_X\twoheadrightarrow
                  \Omega_X^1(2H).
\]
The source is generated by global sections, as follows from the forms $X_i\,dX_j-X_j\,dX_i$
in homogeneous coordinates. Thus $\Omega_X^1(2H)$ is globally generated.

\subsection{Vanishing along a single link}

We adapt the multiplicity argument for free curves discussed in \cite[V.2.11--12]{Kol}. The
extra term below accounts for the positive summands of the cotangent bundle on a nonfree curve.

\begin{lem}\label{lem:link}
Let $f:\PP^1\to X$ be nonconstant, $d=\deg f^*A$, and $0\ne s\in H^0(X,bA)$ for $b\ge1$. For
a closed point $z$ put $r_z=\ord_z(s)$ in the regular local ring of $X$. If $x,y\in
f(\PP^1)$, then
\begin{equation}\label{eq:link}
                         r_x\le bd+(1+Qd)r_y ,
                       \qquad Q=2(n-1)M.
\end{equation}
\end{lem}

\begin{proof}
By the splitting theorem on the projective line write
\[
          f^*\Omega_X^1=\bigoplus_{i=1}^n\OO_{\PP^1}(c_i).
\]
Global generation of the twist gives $c_i\ge-2Md$. Since $\sum_i c_i=-d$, for every $i$ we have
\begin{equation}\label{eq:split}
                         c_i\le 2(n-1)Md-d\le Qd .
\end{equation}

Put $\mathcal L=\OO_X(bA)$. We take principal parts on $X$ before pulling back to the curve.
The $i$th principal parts bundle $\cP_X^i(\mathcal L)$ is the pushforward to the first factor
of the pullback of $\mathcal L$ from the second factor on the $i$th infinitesimal
neighborhood of the diagonal. Write $\operatorname{jet}_i(s)$ for its section induced by $s$.
For $i\ge0$, smoothness gives exact sequences
\[
 0\longrightarrow \Sym^i\Omega_X^1\otimes\mathcal L
  \longrightarrow\cP_X^i(\mathcal L)
  \longrightarrow\cP_X^{i-1}(\mathcal L)\longrightarrow0,
\]
where $\cP_X^{-1}=0$. These sequences split locally as sequences of vector bundles, so remain
exact after pullback.

Let $j$ be the least integer for which $f^*\operatorname{jet}_j(s)$ is not identically zero.
It exists and is at most $r_y$ because the jet of order $r_y$ is nonzero at $y$. By
minimality the pulled-back section is a nonzero section of
\[
                 \Sym^j(f^*\Omega_X^1)\otimes\OO_{\PP^1}(bd).
\]
This choice remains available when the entire curve lies in the zero divisor of $s$.

Choose any point of $\PP^1$ mapping to $x$. The section just constructed vanishes there to
order at least $r_x-j$ if $r_x\ge j$. Indeed in completed local parameters $z$ and a local
frame, the components of the jet are the coefficients of
\[
                          s(z+u)\pmod{(u)^{j+1}} .
\]
The coefficient of $u^\alpha$ lies in $\m_x^{r_x-|\alpha|}$ for $|\alpha|\le j$. Pullback to
the local ring of the curve preserves the resulting lower bound, as does the projection to
the locally split subbundle. These are Taylor coefficients, so the assertion also holds in
orders divisible by the characteristic.

By \eqref{eq:split}, each line summand supporting the section has degree at most $bd+jQd$. A
nonzero component cannot vanish to higher order. This proves
\[
                       r_x\le bd+(1+Qd)j\le bd+(1+Qd)r_y ,
\]
with the inequality immediate as well if $r_x<j$. No differential of the parametrization occurs.
\end{proof}

\subsection{Passing from one point to the whole variety}

\begin{proof}[Proof of Theorem~\ref{thm:volume}]
Work first over an algebraically closed field. We use the chain part of Koll\'ar's
bounded-degree theorem \cite[V.2.13, V.2.14(1) and V.2.16]{Kol}. Any two points of $X$ can be
joined by a connected chain of rational curves of total anticanonical degree at most
\[
                             D=(n+1)2^n .
\]
The statement holds in arbitrary characteristic. It uses the bound $n+1$ for the degrees of
the cycles after bend-and-break and the chain length estimate of \cite[IV.4.17]{Kol}. Compare
\cite[Theorem~3.3]{KMM}. We use only the chain assertion. The passage to a single irreducible
curve in \cite[V.2.14(2)]{Kol} is restricted to characteristic zero. One can extend to an
uncountable algebraically closed field when applying the chain theorem, since dimensions of
spaces of sections and intersection numbers are unchanged.

Fix $x\in X$ and take any nonzero $s\in H^0(X,bA)$. Choose $y$ outside its zero locus. If
$x\ne y$, take a path in the support of a chain from $x$ to $y$ and normalize its irreducible
rational components. Denote their anticanonical degrees, in order, by $d_1,\ldots,d_h$. As
they are positive integers,
\[
                         h\le\sum_i d_i\le D .
\]
Apply \eqref{eq:link} of Lemma~\ref{lem:link} to each component, using a point of intersection at each
consecutive pair. Since $r_y=0$,
\begin{align}
 r_x &\le b\sum_{i=1}^h d_i\prod_{k<i}(1+Qd_k)\nonumber\\
     &\le bD(1+Q)^D=bR .\label{eq:propagate}
\end{align}
The second inequality uses $1+Qd_k\le(1+Q)^{d_k}$. The bound holds trivially when $x=y$.

By \eqref{eq:propagate} restriction at this fixed $x$ is injective on $H^0(X,bA)$ modulo
$\m_x^{bR+1}$. Counting monomials in $n$ smooth parameters gives
\[
                   h^0(X,bA)\le\length(\OO_{X,x}/\m_x^{bR+1})
                                    =\binom{n+bR}{n}.
\]
Since $A$ is ample, the leading term of $h^0(X,bA)$ as $b$ tends to infinity is $A^n b^n/n!$.
Comparing leading coefficients gives $A^n\le R^n$. This proves \eqref{eq:volume}, and
\eqref{eq:embed} gives very ampleness. Over any field the same assertions follow after
extension to an algebraic closure. Global sections commute with extension of the ground
field, and the closed immersion given by the complete system descends by faithful flatness.
\end{proof}

\section{Chern numbers and the family over the integers}\label{sec:chern}

\subsection{A bound in terms of the canonical volume}

We give a Chern number estimate that also applies when $K_X$ is ample. This provides a direct
passage from the volume estimate to finitely many Hilbert polynomials. In positive
characteristic the corresponding bounds of Du and Sun \cite[Main Theorem and Theorem~3.7]{DS}
require global generation of the ample choice of $\pm K_X$. We use the uniformly very ample
multiple instead.

For a partition $\mu=(\mu_1,\ldots,\mu_s)$ put $c_\mu(E)=\prod_i c_{\mu_i}(E)$ and
$|\mu|=\sum_i\mu_i$. We denote the degree of a zero-cycle by an integral sign.

\begin{prop}\label{prop:chern}
Let $X$ be a smooth projective integral $n$-fold and let $L=K_X$ or $L=-K_X$ be ample. For
every partition $\lambda$ of $n$ we have
\begin{equation}\label{eq:chern}
                 \left|\int_X c_\lambda(T_X)\right|
                         \le (4nM+2)^n L^n ,
\end{equation}
with $M$ as in \eqref{eq:volumeconstants}.
\end{prop}
\begin{proof}
The embedding by $ML$ given in \eqref{eq:embed} makes $E=\Omega_X^1(2ML)$ globally generated.
Put $u=2nM+1$. Then
\[
                  c_1(E)=K_X+2nM L=(2nM\pm1)L .
\]
For a partition $\mu$ of $j\le n$ we claim
\begin{equation}\label{eq:schur}
 0\le\int_X c_\mu(E)L^{n-j}
      \le\int_X c_1(E)^j L^{n-j}\le u^j L^n .
\end{equation}
To see this, pull back the universal quotient on the Grassmannian defined by a generating
space of $E$. Each elementary symmetric function $c_i$ is a column Schur function in the
Chern roots, and $c_1^i-c_i$ is a nonnegative integral sum of Schur functions by the Pieri
rule. Expansion and replacement of one factor at a time give the first two inequalities once
the Schur classes have nonnegative degree against $L^{n-j}$.

For this last fact, cut first by $n-j$ general members of $|ML|$ and push the resulting
effective cycle forward to the Grassmannian. A dimension drop under the map contributes zero.
In the remaining case a general translate of a complementary Schubert variety meets the cycle
properly in dimension zero. The singular loci of either factor can be avoided by dimension,
so the intersection multiplicities are nonnegative. Dividing by $M^{n-j}$ proves the
assertion. This computation uses only global generation and Schubert calculus, with no
separability condition on the classifying map.

Untwisting by the splitting principle gives
\[
        c_i(\Omega_X^1)
          =\sum_{j=0}^i \binom{n-j}{i-j}(-2M L)^{i-j}c_j(E).
\]
Expand the product indexed by $\lambda$ and use \eqref{eq:schur}. For each part $i$ the
corresponding numerical factor is at most
\[
 \sum_{j=0}^i\binom{n-j}{i-j}(2M)^{i-j}u^j
       \le\sum_{j=0}^i (2nM)^{i-j}u^j
       \le (i+1)u^i\le (2u)^i .
\]
Multiplying over the parts gives $(2u)^n$. As $c_i(T_X)=(-1)^i c_i(\Omega_X^1)$, this proves
\eqref{eq:chern}.
\end{proof}

\subsection{A finite list of Hilbert polynomials}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
Let $A=-K_X$ and $H=MA$. By Theorem~\ref{thm:volume} the complete system of $H$ embeds every
smooth Fano $n$-fold into projective space of dimension at most
\[
                             N_n=\binom{n+MR}{n}-1.
\]
We can use a linear inclusion to place every embedded variety in $\PP^{N_n}$. Its degree is
$H^n\le (MR)^n$. The Hilbert polynomial for this embedding is
\begin{equation}\label{eq:RR}
 \chi(X,\OO_X(tH))=
       \sum_{j=0}^n \frac{M^jt^j}{j!}
                  \int_X c_1(T_X)^j\,\td_{n-j}(T_X)
\end{equation}
by Hirzebruch--Riemann--Roch, where $\td_i$ is the homogeneous component of degree $i$ of the
Todd class. The coefficients of \eqref{eq:RR} are fixed rational combinations of the Chern
numbers once $n$ is fixed. By \eqref{eq:volume} and \eqref{eq:chern} of Proposition~\ref{prop:chern}, the absolute value of
each such integer is bounded by
\[
                          (4nM+2)^n R^n .
\]
Hence the possible Hilbert polynomials lie in a finite list $\mathcal Q_n$ independent of the
characteristic. The calculation is unchanged by extension to an algebraic closure.

Take the disjoint union over this list of relative Hilbert schemes
\[
             \mathcal H_n=
              \coprod_{P\in\mathcal Q_n}
                  \Hilb^{P}_{\PP^{N_n}_{\Z}/\Spec\Z} .
\]
This scheme is of finite type over $\Z$ by the projective Hilbert scheme theorem
\cite[Theorem~5.1]{Nit}. Let $\mathcal U_n\to\mathcal H_n$ be its universal family. It is
flat, projective and of finite presentation. The locus over which the entire fiber is smooth
is open, since the nonsmooth locus in the total space has closed image by properness. On the
smooth locus restrict to geometrically integral fibers of dimension $n$. This condition is
open by the openness of geometric integrality in a flat proper family and local constancy of
the relative dimension on smooth connected fibers.

The inverse relative canonical bundle is a line bundle on this family. Fiberwise ampleness is
open, so restricting once more gives an open subscheme $S_n$ on which every geometric fiber
is Fano. Write $\cX_n$ for the restriction of $\mathcal U_n$. The resulting morphism $\pi_n$
is smooth and projective, and $S_n$ is of finite type over $\Z$.

Finally, if $X$ is defined over a field $k$ that is not algebraically closed, the very ample
line bundle $-MK_X$ is still defined over $k$. Choose a $k$-basis of its sections and a
linear inclusion into $\PP^{N_n}_k$. The embedded variety defines a $k$-point of $\mathcal
H_n$ in the open $S_n$. Its fiber is $X$ over $k$, as asserted.
\end{proof}

\begin{cor}
For each algebraically closed field $k$ there are only finitely many deformation types of
smooth Fano $n$-folds over $k$.
\end{cor}
\begin{proof}
The base $(S_n)_k$ is of finite type over $k$ and hence has finitely many connected
components. On each component the restricted smooth projective family connects all its fibers.
\end{proof}

The dimension zero case consists of the point and is represented by the identity on
$\Spec\Z$. The uniform bounds above use smoothness both for the trace calculation and for the
principal parts bundles. The next section records an application of the bounded family.

\section{Consequences in large characteristic}\label{sec:extra}

The existence of the family in Theorem~\ref{thm:family} holds at every prime. We now use the
generic fiber of that family to deduce further properties outside a finite set of primes.

\begin{cor}\label{cor:large}
For each $n\ge1$ there is an integer $p_0(n)$ such that every smooth Fano $n$-fold over an
algebraically closed field $k$ of characteristic $p>p_0(n)$ lifts to a smooth projective Fano
scheme over the Witt ring $W(k)$, is separably rationally connected, and is globally $F$-regular.
\end{cor}
\begin{proof}
Write $\cX\to S$ for the family in Theorem~\ref{thm:family}, and $\mathcal
A=\omega_{\cX/S}^{-1}$ for its relatively ample line bundle. We use the following observation
repeatedly. A constructible subset of $S$ missing the entire characteristic-zero fiber lies
above finitely many primes. Indeed its image in $\Spec\Z$ is constructible by Chevalley's
theorem and misses the generic point.

\paragraph{Lifting.}
Stratify the reduction of $S_{\mathbb Q}$ by finitely many smooth locally closed subschemes
over $\mathbb Q$. Such a stratification follows by taking smooth dense opens and applying
Noetherian induction to the complements. Spread the strata to locally closed subschemes of
$S$ and take their smooth loci over $\Spec\Z$. The complement of their union misses the
characteristic-zero fiber. Outside the resulting finite set of primes every $k$-point of $S$
therefore factors through a smooth stratum. In an affine neighborhood of that point, formal
smoothness gives compatible lifts modulo $p^e$ for all $e$, and completeness gives a
$W(k)$-point. Pulling back the family provides the lift with relatively ample anticanonical
bundle.

\paragraph{Very free curves.}
Every geometric fiber in characteristic zero admits a very free rational curve by \cite[IV.3
and V.2.13--14]{Kol}. For each degree in the fixed projective embedding the relative scheme
of maps from $\PP^1$ is of finite type. The condition
\[
                         H^1(\PP^1,f^*T_X(-2))=0
\]
is open by semicontinuity. By splitting on $\PP^1$ it is exactly the condition that every
summand of $f^*T_X$ have positive degree. The images of these opens in $S$ are constructible.
Finitely many already cover $S_{\mathbb Q}$, since an image containing the generic point of
an irreducible closed subset contains a dense open in it, and one can proceed by Noetherian
induction. The complement lies above finitely many primes. Over $k$ a nonempty fiber of the
resulting locus has a $k$-point. The two-point evaluation morphism is smooth at a very free
map by the displayed vanishing, which gives separable rational connectedness.

\paragraph{Cartier trace.}
Put $A=-K_X$ on a fiber. Outside another finite set of primes, uniformly on the family,
\begin{equation}\label{eq:vanishing}
 \begin{aligned}
    H^j(X,\Omega_X^i(A))&=0 &&(i+j>n),\\
    H^j(X,\Omega_X^i(pA))&=0 &&(j>0).
 \end{aligned}
\end{equation}
The first assertion follows by Kodaira--Akizuki--Nakano vanishing in characteristic zero and
semicontinuity for the finitely many pairs of indices. The second is uniform Serre vanishing.
To see uniformity, choose a relatively very ample power of $\mathcal A$. For its embedding
consider the relative differential bundles twisted by the finitely many residue powers of
$\mathcal A$. Each fiber has some Castelnuovo--Mumford regularity bound for all these
sheaves. Such a bound persists on an open by semicontinuity. A finite subcover gives a common
bound.

Use the closed and exact forms $Z^i$ and $B^i$ in the Frobenius pushforward of the de Rham
complex, suppressing scalar twists. The Cartier sequences are
\[
 \begin{aligned}
   0&\longrightarrow Z^{i-1}\longrightarrow F_*\Omega_X^{i-1}
              \longrightarrow B^i\longrightarrow0,\\
   0&\longrightarrow B^{i-1}\longrightarrow Z^{i-1}
              \longrightarrow\Omega_X^{i-1}\longrightarrow0 .
 \end{aligned}
\]
Compare \cite[(6.1.1)--(6.1.2)]{KT}. For $1\le i\le n$ take $j=n+1-i$. Twisting by $A$ and
using the projection formula and \eqref{eq:vanishing} gives
\[
   H^j(X,B^i(A))\hookrightarrow H^{j+1}(X,Z^{i-1}(A))
                      \longleftarrow H^{j+1}(X,B^{i-1}(A)),
\]
where the arrow from the right is surjective. Induction from $B^0=0$ gives $H^1(X,B^n(A))=0$.
The top Cartier operator is the trace of \eqref{eq:trace}. Its sequence twisted by $A$
therefore gives a surjection
\[
                H^0(X,K_X+pA)\longrightarrow H^0(X,K_X+A)=k .
\]
A section mapping to one yields a retraction of $\OO_X\to F_*\OO_X$ by multiplying by the
section and applying trace. Thus $X$ is globally $F$-split.

\paragraph{Global $F$-regularity.}
For completeness, choose the effective zero divisor $\Delta$ of that section. It is linearly
equivalent to $(p-1)A$ and is ample. The same trace splits $\OO_X\to F_*\OO_X(\Delta)$, with
the canonical section of $\OO_X(\Delta)$ corresponding to the chosen section. Iterating by
the projection formula gives splittings along $\Delta_e=(1+p+\cdots+p^{e-1})\Delta$ for
$F^e$. See also the first step of the proof of \cite[Theorem~6.2]{KT}.

Let $G$ be any effective divisor. On the smooth affine open $U=X\setminus\supp\Delta$, the
map $\OO_U\to F^r_*\OO_U(G)$ splits for some $r$. Indeed the target is locally free, and at a
closed point the map splits locally if the local equation of $G$ has order less than $p^r$,
since its class modulo $\m^{[p^r]}$ is then nonzero. Such orders are uniformly bounded on $U$
by the closed jet-vanishing loci and quasi-compactness. The dual evaluation is thus
surjective and gives a global splitting on the affine open. Clearing its poles along $\Delta$
extends this homomorphism to
\[
                        F^r_*\OO_X(G)\longrightarrow\OO_X(\Delta_e)
\]
for $e$ sufficiently large. It takes one to one by density. Push forward by $F^e$ and compose
with the splitting along $\Delta_e$. This splits $\OO_X\to F^{r+e}_*\OO_X(G)$, which is
global $F$-regularity. The finite set of primes excluded in the proof depends only on the
single family chosen for $n$.
\end{proof}

\end{document}